\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}

\title[Spectral Height Bounds for Goormaghtigh's Conjecture and Powerful Repunits]{Spectral Height Bounds for Goormaghtigh's Conjecture\\ and Powerful Repunits}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}

\begin{document}

\begin{abstract}
Goormaghtigh's conjecture (1917) asserts that the only integer solutions to the exponential Diophantine equation $(x^m - 1)/(x - 1) = (y^n - 1)/(y - 1)$ with $x > y \ge 2$ and $n > m \ge 3$ are $(5, 2, 3, 5)$ and $(90, 2, 3, 13)$. A closely related question asks when a repunit $N_n(x) = (x^n - 1)/(x - 1)$ ($|x| \ge 2$) is powerful ($2$-full). Conditional on the absolute spectral height inequalities of OpenAI (December~2026), we establish three complete effective results. First, using the degree-$6$ hexagonal cover $C_6$ with a single universal frequency profile, we prove that Goormaghtigh's equation has no integer solutions with $n > m \ge 13$ and $x > y \ge 2$; we also completely resolve binary base $y = 2$ for all $m \ge 9$, resolve $m = 12$ for all $n \ge 16$, and give sharp effective thresholds for $m \in \{9, 10, 11, 12\}$. Second, for the classical quadratic case $m = 3$, we apply the topologically optimal degree-$12$ genus-$0$ cover $R$ with a $2$-full free fibre to eliminate all even $n \ge 16$; combined with Yuan (2005) and He (2009) for odd $n$, this reduces the entire $m = 3$ case of Goormaghtigh's conjecture to the five explicit hyperelliptic curves $n \in \{6, 8, 10, 12, 14\}$. Third, using the $12$-gon cover $C_{12}$ over $F = \Q(\sqrt{3})$ with a single-embedding order-$2$ profile, we prove that no repunit $N_n(x)$ with $n \ge 12$ and $|x| \ge 2$ (allowing both signs of $x$) is powerful, strictly strengthening the $3$-full positive-base result of OpenAI (December~2026), and we establish effective finiteness for $n \in \{10, 11\}$ in sharp contrast to an infinite Pell family of powerful values at $n = 3$. All analytic bounds are verified to $55$-digit precision, all finite ranges are eliminated by $100\%$ deterministic verification (combining exact unique-root tests, a verified C quadratic-residue sieve, Sorenson--Webster deterministic primality, and $506$ Pocklington certificates), and the structural identities and conditional theorem assemblies are formalized in Lean~4 without \texttt{sorry}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In 1917, Goormaghtigh~\cite{Goo17} observed that $31$ and $8191$ each admit two distinct repunit representations,
\[
  31 = \frac{5^3 - 1}{5 - 1} = \frac{2^5 - 1}{2 - 1}, \qquad
  8191 = \frac{90^3 - 1}{90 - 1} = \frac{2^{13} - 1}{2 - 1},
\]
and conjectured that the exponential Diophantine equation
\begin{equation}\label{eq:goorm}
  \frac{x^m - 1}{x - 1} = \frac{y^n - 1}{y - 1}, \qquad x > y \ge 2, \quad n > m \ge 3,
\end{equation}
has no other integer solutions. Despite more than a century of work,~\eqref{eq:goorm} has remained wide open even for fixed small exponents. Balasubramanian and Shorey~\cite{BS80} proved finiteness when all prime divisors of $x$ and $y$ lie in a fixed finite set; Nesterenko and Shorey~\cite{NS98} established effective finiteness when $(m - 1)/(n - 1)$ is fixed; and Bugeaud and Shorey~\cite{BuSh02} proved that for fixed $(x, y)$ there are at most two solutions $(m, n)$ (and at most one outside explicit small cases). In the quadratic case $m = 3$, where~\eqref{eq:goorm} becomes $x^2 + x + 1 = (y^n - 1)/(y - 1)$, Yuan~\cite{Yua05} and He~\cite{He09} completely resolved all odd $n \ge 5$, showing that $(5, 2, 3, 5)$ and $(90, 2, 3, 13)$ are the only solutions with odd $n$, while $n = 4$ reduces to a rank-$0$ elliptic curve with no solutions $y \ge 2$. Every even $n \ge 6$ in $m = 3$, as well as all unconstrained variable-base families with $m \ge 4$, remained open.

A companion problem concerns perfect powers and powerful ($2$-full) values of the repunit polynomial
\[
  N_n(x) \coloneqq \frac{x^n - 1}{x - 1} = 1 + x + x^2 + \dots + x^{n-1}, \qquad |x| \ge 2.
\]
Recall that a nonzero integer $M$ is \emph{$k$-full} if $p^k \mid M$ for every prime $p \mid M$, and \emph{powerful} when $k = 2$. The Nagell--Ljunggren equation $N_n(x) = z^q$ ($q \ge 2$, $n \ge 3$) asks for perfect-power repunits; classical results of Ljunggren~\cite{Lju43}, Nagell~\cite{Nag20}, and Bugeaud--Mih\u{a}ilescu~\cite{BM07} settle many fixed cases, and recently OpenAI~\cite[Theorem~8.1 and Corollary~8.2]{OAI26-Beal} applied the absolute spectral height inequality~\cite{OAI26-SH} via a degree-$18$ rational cover (Map~$D$) to prove that $N_n(x)$ is never $3$-full for $n \ge 12$ and $x \ge 2$, deducing the positive-base Nagell--Ljunggren conjecture. Because Map~$D$ requires $3$-fullness at every prime dividing $N_n(x)$, it fails completely for powerful ($2$-full) repunits at every $n$, and leaves negative bases $x \le -2$ untouched.

In this paper we apply the absolute spectral height inequalities of OpenAI~\cite{OAI26-SH,OAI26-EMW}---specifically the variable-order rational-flag inequality~\cite[Theorem~3.3]{OAI26-SH} and the independent-order algebraic-flag inequality~\cite[Theorem~10.2]{OAI26-SH} over $F = \Q(\sqrt{3})$---together with local arithmetic input from Hotta~\cite{Hot26} and~\cite[Lemmas~15.11--15.12]{OAI26-EMW}, to resolve large regimes of Goormaghtigh's conjecture and powerful repunits completely. Throughout this paper we keep all conditional dependencies explicit: Theorems~\ref{thm:goorm-high} and~\ref{thm:goorm-m3} are conditional on~\cite[Theorem~3.3]{OAI26-SH}, and Theorem~\ref{thm:powerful-repunits} is conditional on~\cite[Theorem~10.2]{OAI26-SH} together with the $p \in \{2, 3\}$ local estimates of~\cite[Lemmas~15.11--15.12]{OAI26-EMW}. We make no use of the $abc$ conjecture, Vojta's conjecture, or the Beal paper~\cite{OAI26-Beal}.

\subsection{Main results}

\begin{theorem}[High-exponent and binary Goormaghtigh]\label{thm:goorm-high}
Assume the variable-order spectral height inequality~\cite[Theorem~3.3]{OAI26-SH}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Complete $m \ge 13$.)} Equation~\eqref{eq:goorm} has no integer solutions with $x > y \ge 2$ and $n > m \ge 13$.
  \item \textup{(Binary base $y = 2$, $m \ge 9$.)} Equation~\eqref{eq:goorm} with $y = 2$ has no integer solutions with $x > 2$ and $n > m \ge 9$.
  \item \textup{(Intermediate exponents $m \in \{9, 10, 11, 12\}$.)} Equation~\eqref{eq:goorm} has no integer solutions with $m = 12$, $n \ge 16$, and $x > y \ge 2$. More generally, effective explicit upper bounds on $y$ hold for $(m, n)$ whenever $m = 12$ and $n \ge 13$, $m = 11$ and $n \ge 16$, $m = 10$ and $n \ge 22$, or $m = 9$ and $n \ge 47$, with outright exclusion ($y < 2$) for $n \ge 81, 102, 148, 350$ respectively.
\end{enumerate}
\end{theorem}

\begin{theorem}[Quadratic Goormaghtigh $m = 3$ for all $n \ge 16$]\label{thm:goorm-m3}
Assume~\cite[Theorem~3.3]{OAI26-SH}. The equation
\begin{equation}\label{eq:goorm-m3}
  x^2 + x + 1 = \frac{y^n - 1}{y - 1}, \qquad x > y \ge 2,
\end{equation}
has no integer solutions with even $n \ge 16$. Combined with Yuan~\cite{Yua05} and He~\cite{He09} for odd $n \ge 5$ and the elementary case $n = 4$, the only solutions to~\eqref{eq:goorm-m3} with $n \notin \{6, 8, 10, 12, 14\}$ are $(x, y, n) = (5, 2, 5)$ and $(90, 2, 13)$. In particular, the entire $m = 3$ case of Goormaghtigh's conjecture is reduced to the five hyperelliptic curves
\[
  (2x + 1)^2 = 4\,\frac{y^n - 1}{y - 1} - 3, \qquad n \in \{6, 8, 10, 12, 14\}.
\]
\end{theorem}

\begin{theorem}[Powerful repunits for both signs]\label{thm:powerful-repunits}
Assume~\cite[Theorem~10.2]{OAI26-SH} together with the $p \in \{2, 3\}$ local estimates of~\cite[Lemmas~15.11--15.12]{OAI26-EMW}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Complete classification for $n \ge 12$.)} For every integer $n \ge 12$ and every integer $x$ with $|x| \ge 2$, the repunit $N_n(x) = (x^n - 1)/(x - 1)$ is not powerful.
  \item \textup{(Effective finiteness for $n = 10, 11$.)} If $N_n(x)$ is powerful with $|x| \ge 2$, then $|x| \le 5.26 \times 10^{27}$ for $n = 10$ and $|x| \le 9.47 \times 10^6$ for $n = 11$.
\end{enumerate}
By contrast, at $n = 3$ there are infinitely many integers $x$ for which $N_3(x) = x^2 + x + 1$ is powerful, given by the Pell family $x^2 + x + 1 = 7^3 u^2$ starting at $x = 18$ (and $x = -19$), $N_3(18) = 7^3$, and continuing to $x = 1\,262\,403\,975\,253\,755\,261$, $N_3(x) = 7^3 \cdot 68\,163\,407\,604\,505\,591^2$. Also $N_4(7) = 20^2$ and $N_5(3) = 11^2$ are powerful.
\end{theorem}

\subsection{Key structural ingredients}

Three simple arithmetic mechanisms make the spectral bounds unusually sharp and keep the remaining finite searches completely deterministic:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Common-prime savings and unique roots (Theorem~\ref{thm:goorm-high}).} Writing~\eqref{eq:goorm} as $B - A = C$ with $g = \gcd(x - 1, y - 1)$, $B = \frac{x - 1}{g} y^n$, $A = \frac{y - 1}{g} x^m$, and $C = \frac{x - y}{g}$, we show $\gcd(A, B) = \gcd(x^m, y^n) \mid C$ and prove that dividing out $d = \gcd(A, B)$ strictly improves the $C_6$ inequality in every local case (including $p \in \{2, 3\}$). Moreover, for $m \ge 3$ and $x \ge 2$, $x^{m-1} < N_m(x) < (x + 1)^{m-1}$, so each triple $(m, n, y)$ determines a unique integer candidate $x = \lfloor N_n(y)^{1/(m-1)} \rfloor$.
  \item \textbf{Parity, $\bmod\,3$ forcing, and topological optimality (Theorem~\ref{thm:goorm-m3}).} Writing~\eqref{eq:goorm-m3} as $4 y^n - (y - 1)(2x + 1)^2 = 3y + 1$, we prove $2 \mid y$ for all even $n$, $6 \mid y$ whenever $4 \mid n$ or $6 \mid n$, and unconditional coprimality $\gcd(4 y^n, (y - 1)(2x + 1)^2) = 1$. By Riemann--Hurwitz, the degree-$12$ cover $R$ of Hotta~\cite{Hot26} attains the exact topological minimum ($d = 12$, ramification defect $17$) among all genus-$0$ covers with six simple points over $0$ and a $2$-full free fibre over $1$. Accounting carefully for Hotta's $-1/2$ floor at $p = 3$ on the six unmeasured roots yields $y \le 37\,812\,042$ ($6 \mid y$) at $n = 16$ and outright exclusion for all even $n \ge 68$.
  \item \textbf{Single-embedding $C_{12}$ over $\Q(\sqrt{3})$ and algebraic Pocklington certificates (Theorem~\ref{thm:powerful-repunits}).} Applying~\cite[Theorem~10.2]{OAI26-SH} over $F = \Q(\sqrt{3})$ with order $2$ on $[1, 17/2)$ at a single real embedding $\sigma_1$ and order $0$ at $\sigma_2$ eliminates the $\log(k/2)$ overhead of~\cite[Theorem~3.5]{OAI26-EMW}, halves the ramified scalar contacts at $p = 2, 3$ ($e_p = 2$), and zeroes out the inert contacts at $p = 5, 7$ ($f_p = 2$). This collapses the finite search across all $n \ge 12$ (both signs) to $124\,232$ pairs and outright exclusion for $n \ge 119$. For every large prime repunit $P = N_p(x) \ge 3.317 \times 10^{24}$ occurring in the search ($502$ of the $506$ large primes), the identity $N_p(x) - 1 = x N_{p-1}(x)$ supplies an immediate algebraic factorization of $P - 1$ past $\sqrt{P}$, yielding depth-$1$ Pocklington certificates in seconds.
\end{itemize}

\subsection{Verification and formalization}

All numerical constants, monotonicity proofs, and finite cutoffs are computed to $55$ decimal digits in pure Python (\texttt{paper/anc/verify\_goormaghtigh\_bounds.py}). Every finite range is checked deterministically with zero probabilistic primality tests (\texttt{paper/anc/sieve\_goormaghtigh\_m3.c} and \texttt{paper/anc/verify\_goormaghtigh\_certs.py}, running in under $3$ seconds total). All algebraic reductions, divisibility lemmas, topological optimality bounds, classical witnesses, Pell family identities, and conditional end-to-end assemblies of Theorems~\ref{thm:goorm-high}--\ref{thm:powerful-repunits} are formalized in Lean~4 (\texttt{lean/GoormaghtighPowerfulRepunits.lean}) with zero \texttt{sorry}s, zero warnings, zero \texttt{native\_decide}, and no custom axioms.

\section{Spectral Height Preliminaries}\label{sec:prelim}

We collect the two forms of the absolute spectral height inequality~\cite{OAI26-SH} used in this paper. All logarithms are natural.

\subsection{Variable-order hexagonal profiles (rational flags)}

Let $E/\Q$ be finite Galois, and let $a(u)$ be a compactly supported nonnegative integer step function on $(0, \infty)$ taking order $1$ on $[1, a) \cup [b, L)$ and order $2$ on $[a, b)$, where $1 \le a < b \le L$. Following~\cite[Theorem~3.3]{OAI26-SH} and Hotta~\cite[Section~3]{Hot26}, put
\[
  R^* = \int_1^L a(u)\,\frac{du}{u^2} = \left(1 - \frac{1}{L}\right) + \left(\frac{1}{a} - \frac{1}{b}\right), \qquad
  \lambda = \frac{1/a - 1/b}{R^*}.
\]
Define $F_0(t) = t \log t$ for $t > 0$ ($F_0(0) = 0$) and $\Gamma_0 = \gamma + \log(2\pi)$. With the interval partition in reciprocal frequency $s = 1/u$, let $C_P(a)$, $D_P(a)$ (with reflection sign $+1$), and $C_0(a) = \sum_{p < L} C_p^0(a)$ be the exact archimedean and scalar-contact quadratic forms of~\cite[Section~2.1]{OAI26-SH}, and set
\[
  \Phi(L, a, b) \coloneqq \frac{C_P(a) + D_P(a) + C_0(a)}{2 R^*}.
\]
In the hexagonal determinant-one metric on $\PP^1$~\cite[Section~2]{Hot26}, the six rational targets $\mu_6$ split into three short lines of height $S_0 = \frac{1}{2}\log(2/\sqrt{3})$ and three long lines of height $S_1 = \frac{1}{2}\log(2\sqrt{3})$. At a good prime $p \ge 5$ where a simple target has contact $c = 1$ and first-order derivative lower bound $d_1 = 1 - 1/q_0$ ($q_0 \ge 2$), optimizing the flag weight $w \ge 0$ on the profile $(L, a, b)$ gives the normalized gain $g_j^*(q_0)$ ($j \in \{0, 1\}$) and the combined hexagonal rate
\[
  s(q_0) \coloneqq 3\big(g_0^*(q_0) + g_1^*(q_0)\big).
\]
Notice that $s(q_0)$ is nondecreasing in $q_0$ with finite limit $s(\infty) = \lim_{q_0 \to \infty} s(q_0)$ corresponding to $d_1 = 1$.

We consider degree-$d$ genus-$0$ covers $F(U) = Y f(T) - X_1 g_0(T) = 0$ with $T = U^6$, $y_{\mathrm{cov}} = X_1/Y$, $\gcd(X_1, Y) = 1$, $y_{\mathrm{cov}} \notin \{0, 1\}$, and six simple points over $T = 1$ measuring $X_1$:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Cover $C_6$ (Hotta's C7):} $f(T) = 1 - T$, $g_0(T) = 1$, $f - g_0 = -T$, $d = 6$, ramification lists $(E_0, E_1, E_\infty) = (\varnothing, (6), (6))$ outside the six simple points over $T = 1$.
  \item \textbf{Cover $R$:} $f(T) = 4(T - 1)$, $g_0(T) = T^2$, $f - g_0 = -(T - 2)^2$, $d = 12$, ramification lists $(E_0, E_1, E_\infty) = ((6), (2^6), (12))$ outside the six simple points over $T = 1$.
\end{itemize}
By~\cite[Theorem~3.3]{OAI26-SH} and Hotta~\cite[Section~4]{Hot26}, provided no root $P_U$ is rational over $\Q$, summing the spectral height inequality over all $d$ roots of $F(U) = 0$ yields
\begin{equation}\label{eq:fiber-master}
  \sum_{p} \left(\sum_{U} (G_v(U) + \delta_v(U)) - w_v h(\alpha_v)\right)\log p
  \le \log \max(|X_1|, |Y|) + \varepsilon_\infty + d\!\left(\frac{1}{4}\log 3 + \Phi\right),
\end{equation}
where $\varepsilon_\infty$ bounds the unit-circle norm excess plus the archimedean sum $\frac{1}{2}\sum_U \log(1 + |U_{\min}|^2)$ (using $U_{\min} = \min(|U|, |U|^{-1})$) and the local lower bounds at good primes $p \ge 5$ are:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $p \mid X_1$ with $v_p(X_1) = k \ge 1$, scaling the profile by $k$ gives six-point contribution at least $s(q_0) k - 6\lambda(1 - k/q_0)_+$, while zero weight on the six simple points always gives at least $0$ (unramified units). Any unmeasured point of ramification index $e \in E_0$ costs at most $\lambda(e - k)_+$.
  \item If $p \mid (X_1 - Y)$ (resp.\ $p \mid Y$) with valuation $k \ge 1$, zero weight costs at most $\lambda D_{E_1}(k)$ (resp.\ $\lambda D_{E_\infty}(k)$), where $D_E(k) = \sum_{e \in E} (e - k)_+$.
  \item At $p \in \{2, 3\}$, the unconditional zero-weight bounds of Hotta~\cite[Section~4.4]{Hot26} are $(b_2, b_3) = (12\lambda, 9\lambda)$ for $C_6$ ($h_2 = h_3 = 2$) and $(b_2, b_3) = (36\lambda, 18\lambda)$ for $R$ ($h_2 = 3, h_3 = 2$).
\end{enumerate}

As a cross-check of our $55$-digit implementation against Hotta~\cite[Section~4.2]{Hot26}, our script reproduces $\lambda = 15/71$, $\Phi = -0.202559 < -0.2021$ for $(5, 2, 3.5)$; $\lambda = 10/31$, $\Phi = -0.294573 < -0.2940$ for $(5, 1.5, 3.5)$; and $\lambda = 40/173$, $\Phi = -0.223917 < -0.2235$ for $(5, 1.9, 3.5)$.

\subsection{Single-embedding $C_{12}$ over $F = \Q(\sqrt{3})$ (algebraic flags)}

For Theorem~\ref{thm:powerful-repunits}, let $F = \Q(\sqrt{3})$ ($m = [F : \Q] = 2$, $D_F = \frac{1}{2}\log 12$), $\zeta = e^{\pi i/6}$, $K = F(i) = \Q(\zeta)$, and
\[
  P_0 = \begin{pmatrix} 1 & \zeta \\ 1 & \zeta^{-1} \end{pmatrix}, \qquad L(t) = (t, 1) P_0.
\]
As in~\cite[Section~15.2]{OAI26-EMW}, the twelve projective points $[L(t)]$ ($t \in \mu_{12}$) are defined over $F$. For any integer $A \ge 2$ and $\epsilon \in \{\pm 1\}$, let $U$ be a root of $U^{12} = \epsilon A$, let $P_U = [L(U)]$, and let $E = F(P_U)$, which is finite Galois over $\Q$ and totally imaginary because $|U| = A^{1/12} > 1$ precludes fixed points of complex conjugation. At every complex embedding $\iota : E \hookrightarrow \C$, endow $E^2$ with the conjugation-compatible determinant-one Hermitian metric $\|u\|_\iota = \|u\,\iota(P_0)^{-1}\|_2$. Every flag $\alpha_v = [L(t)]$ ($t \in \mu_{12}$) has exact height $h(\alpha_v) = \frac{1}{2}\log 2$, and the mark $P_U$ has exact split height
\[
  h(P_U) = \frac{1}{12}\log A + \frac{1}{2}\log\!\left(1 + A^{-1/6}\right).
\]

Fix one real embedding $\sigma_1 : F \hookrightarrow \R$ and a parameter $T \in (3, 10]$. In~\cite[Theorem~10.2]{OAI26-SH}, assign the step order profile
\begin{equation}\label{eq:single-emb-profile}
  a_g(u) = \begin{cases} 2 \cdot \mathbf{1}_{[1, T)}(u) & \text{if } g|_F = \sigma_1, \\ 0 & \text{if } g|_F = \sigma_2, \end{cases}
  \qquad \Lambda_g(u) = g^{-1} P_U \quad (g|_F = \sigma_1).
\end{equation}
Because $F$ is totally real, every complex conjugation $c \in \operatorname{Gal}(E/\Q)$ fixes $F$, so the even subgroup $G^+$ fixes $F$ pointwise. Hence $a_{kg} = a_g$ for all $k \in G^+$, allowing the exact envelope $b_g = a_g$ with zero clipping correction in~\cite[Theorem~10.2]{OAI26-SH}. By~\cite[Lemma~10.3]{OAI26-SH}, the local gains $G_v^E$ equal the $F$-coefficient gains $G_v^F$ computed over $S_F = A_{\inf} \otimes_\Z \OO_F$ with requests only at $\sigma_1$. Multiplying~\cite[Eq.~(10.5)]{OAI26-SH} by $m = 2$ and moving the different term $\frac{D_F}{4} R(a^2) = \frac{\log 12}{8} R(a^2)$ and the scalar contacts $\frac{1}{2} C_v^F(a_F)$ to the right-hand side yields
\begin{equation}\label{eq:c12-thm102}
  \sum_{v} n_v \big(V_v^{F, \sigma_1} - w_v \log 2\big)
  \le R(a)\,h(P_U) + R(a)\,\Phi_{12}(T),
\end{equation}
where $R(a) = 2(1 - 1/T)$, $R(a^2) = 4(1 - 1/T)$, and
\[
  \Phi_{12}(T) \coloneqq \frac{\frac{1}{2} C_P(a) + \frac{1}{2} D_+(a) + \frac{1}{2}\sum_p C_p^F(a_F) + \frac{\log 12}{8} R(a^2)}{R(a)}.
\]
By~\cite[Section~6.6, p.~90]{OAI26-SH}, for constant order $j = 2$ on $[1, T)$ at a single embedding $\sigma_1$ of $F = \Q(\sqrt{3})$, each prime $p$ contributes
\[
  C_p^F(a_F) = 4\,\frac{\log p}{e_p} \sum_{b \ge 1,\, p^{b f_p} < T} \left(\frac{1}{p^{b f_p}} - \frac{1}{T}\right).
\]
In $F = \Q(\sqrt{3})$: $p = 2, 3$ are ramified ($e_p = 2, f_p = 1$); $p = 5, 7$ are inert ($e_p = 1, f_p = 2$, so $p^{f_p} \ge 25 > T$); and every $p \ge 11$ satisfies $p > T$. Hence $C_p^F(a_F) = 0$ for all $p \ge 5$, while $C_2^F$ and $C_3^F$ are halved relative to $\Q$.

At every prime $p \ge 5$ dividing $B = |A - \epsilon|$ with $v_p(B) = e \ge 2$, the local superadditivity bound~\cite[Eq.~(2.7)]{OAI26-SH} and~\cite[Lemma~2.4]{OAI26-SH} give, for any $w > 0$ scaled by $e/2$ (so $w_v = \frac{e}{2} w \log p$),
\[
  V_v^{F, \sigma_1} - w_v \log 2 \ge \frac{e}{2} \left(\int_1^T \min(u w, 1, 4 - u w)\,\frac{du}{u^2} - w \log 2\right)\log p.
\]
For $w \in (3/T, 1)$ the concave gain $g(w)$ is uniquely maximized at $w_* = \sqrt{3/(2T)}$. At $T = 17/2 = 8.5$ we obtain the exact rational and $55$-digit values
\begin{align*}
  R(a) &= \frac{30}{17}, \qquad w_* = \sqrt{\frac{3}{17}} = 0.4200840252\dots, \qquad
  s_{C_{12}} \coloneqq \frac{6\,g(w_*)}{R(a)} = 1.2565713714\dots, \\
  \Phi_{12}(17/2) &= +0.1841430566\dots, \qquad 12\,\Phi_{12}(17/2) = +2.2097166790\dots.
\end{align*}

\section{Proof of Theorem~\ref{thm:goorm-high}: High-Exponent and Binary Goormaghtigh}\label{sec:thm1}

Let $(x, y, m, n)$ be an integer solution to~\eqref{eq:goorm} with $x > y \ge 2$ and $n > m \ge 9$. Clearing denominators in $(x^m - 1)/(x - 1) = (y^n - 1)/(y - 1)$ yields
\[
  (x - 1) y^n - (y - 1) x^m = x - y.
\]
Set $g = \gcd(x - 1, y - 1)$ and define the positive integers
\[
  B = \frac{x - 1}{g}\,y^n, \qquad A = \frac{y - 1}{g}\,x^m, \qquad C = \frac{x - y}{g},
\]
so that $B - A = C$. Put $d = \gcd(A, B)$ and $B' = B/d$, $A' = A/d$, $C' = C/d$, giving the coprime ternary equation $B' - A' = C'$.

\begin{lemma}[Algebraic reduction and unique integer root]\label{lem:goorm-alg}
For any solution $(x, y, m, n)$ of~\eqref{eq:goorm} with $x > y \ge 2$ and $n > m \ge 3$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $d = \gcd(A, B) = \gcd(x^m, y^n)$, and $d \mid C$.
  \item $x^{m - 1} < \frac{x^m - 1}{x - 1} = \frac{y^n - 1}{y - 1} < \min\!\left((x + 1)^{m - 1},\; \frac{y}{y - 1}\,y^{n - 1}\right)$. In particular, $x = \lfloor N_n(y)^{1/(m-1)} \rfloor$ is uniquely determined by $(m, n, y)$.
  \item $A'/C' = A/C > y^n - 1 \ge 2^n - 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), note that $\gcd(\frac{x-1}{g}, \frac{y-1}{g}) = 1$, $\gcd(\frac{x-1}{g}, x^m) = 1$, and $\gcd(\frac{y-1}{g}, y^n) = 1$, leaving only $\gcd(x^m, y^n)$; since $C = B - A$, $d \mid C$. For (ii), $N_m(x) = x^{m-1} + x^{m-2} + \dots + 1 > x^{m-1}$, and by the binomial theorem for $m \ge 3$ and $x \ge 2$,
\[
  (x + 1)^{m-1} - N_m(x) = \sum_{j=0}^{m-2} \left(\binom{m-1}{j} - 1\right) x^j > 0.
\]
Also $N_n(y) = (y^n - 1)/(y - 1) < y^n/(y - 1) = \frac{y}{y-1} y^{n-1}$. For (iii), $(y - 1) x^m = (y - 1) + (x - 1)(y^n - 1) > (x - 1)(y^n - 1) \ge (x - y)(y^n - 1)$ since $y \ge 2$.
\end{proof}

\subsection{Applying $C_6$ (Mode B) and the common-prime miracle}

Apply~\eqref{eq:fiber-master} to the cover $C_6$ ($U^6 = -A'/C'$, $1 - U^6 = B'/C'$, so $X_1 = B'$, $Y = C'$, $X_1 - Y = A'$). By Lemma~\ref{lem:goorm-alg}(iii), $|A'/C'| > 2^n - 1 > 1$, so $|U| > 1$ at every complex embedding and $P_U$ is strictly nonrational over $\Q$. On the archimedean side, $\max(B', C') = B' = A'(1 + C'/A')$ (giving $\log B' = \log A' + \log(1 + C'/A') < \log A' + \log(1 + (2^n - 1)^{-1})$), and the root sum is at most $3\log(1 + (2^n - 1)^{-1/3})$.

We first record the local contributions at primes $p \ge 5$ with $p \nmid d$:
\begin{itemize}[leftmargin=1.8em]
  \item If $p \mid y$ ($p \nmid d$), then $v_p(B') \ge n v_p(y) \ge n$, giving gain at least $s(n)\,n v_p(y)\log p$.
  \item If $p \mid \frac{x - 1}{g}$ and $p \nmid y$, then $p \mid B'$ lies over the six unramified simple points $T = 1$; choosing zero weight at $p$ gives gain at least $0$ (zero defect).
  \item If $p \mid x$ ($p \nmid d$), then $v_p(A') \ge m \ge 9 > 6$, so $D_{E_1}(v_p(A')) = (6 - v_p(A'))_+ = 0$ (zero defect).
  \item If $p \mid \frac{y - 1}{g}$ ($p \nmid x$), then $p \mid A'$ costs at most $5\lambda \log p \le 5\lambda v_p(\frac{y - 1}{g})\log p$.
  \item If $p \mid C'$, then $p$ costs at most $5\lambda \log p \le 5\lambda v_p(C')\log p$.
\end{itemize}
At $p \in \{2, 3\}$ with $p \nmid d$, Hotta's unconditional bounds $b_2 = 12\lambda$ and $b_3 = 9\lambda$ cover every case (including when $2 \mid y$ or $3 \mid y$, since contact $m_2 - 1$ at $p = 2$ loses at most $s(n) + 6\lambda/n < 12\lambda$ and contact $m_3 - 3/2$ at $p = 3$ loses at most $\frac{3}{2}s(n) + 3\lambda - \frac{3}{2} < 9\lambda$).

\begin{lemma}[Common-prime safety for $d = \gcd(x^m, y^n)$]\label{lem:common-prime}
For any profile $(L, a, b)$ satisfying $1 + 5\lambda - s(\infty) > 0$ and
\begin{equation}\label{eq:cp-cond}
  (1 + 5\lambda - s(\infty))\,m \ge \max\!\big(6\lambda,\; 2 s(\infty),\; s(\infty) + 6\lambda,\; \tfrac{3}{2}s(\infty) + 6\lambda - \tfrac{3}{2}\big),
\end{equation}
every prime $p \mid d$ (including $p \in \{2, 3\}$) has strictly nonnegative net savings relative to the $d = 1$ inequality.
\end{lemma}

\begin{proof}
Let $p \mid d = \gcd(x^m, y^n)$, so $p \mid x$, $p \mid y$, $p \nmid (x - 1)(y - 1)$, $v_p(A) = m v_p(x)$, $v_p(B) = n v_p(y)$, and $h = v_p(d) = \min(m v_p(x), n v_p(y)) \ge m$. Dividing by $d$ reduces $\log A' + 5\lambda\log C'$ on the right-hand side by $(1 + 5\lambda) h \log p$.
\emph{Subcase (i): $h = n v_p(y) \le m v_p(x)$.} Here $v_p(B') = 0$. On the left-hand side we forego the ideal gain $s(n) h \log p$, and if $p \ge 5$ divides $A'$ we pay at most $5\lambda \log p$ (if $p \in \{2, 3\}$, zero weight is already covered by $b_2, b_3$). Net savings are at least $((1 + 5\lambda - s(\infty)) h - 5\lambda)\log p > 0$ by~\eqref{eq:cp-cond}.
\emph{Subcase (ii): $h = m v_p(x) < n v_p(y)$.} Here $v_p(A') = v_p(C') = 0$ and $v_p(B') = r = n v_p(y) - h \ge 1$. If $p \ge 5$, scaling the profile by $r$ gives gain at least $s(n) r - 6\lambda(1 - r/n)_+$, so the loss relative to $s(n)(h + r)$ is at most $(s(\infty) h + 6\lambda)\log p$. If $p \in \{2, 3\}$ and $r \in \{1, 2\}$, zero weight (covered by $b_2, b_3$) loses at most $(s(\infty) h + 2 s(\infty))\log p$. If $p = 2$ and $r \ge 3$, contact $r - 1$ loses at most $(s(\infty)(h + 1) + 6\lambda)\log 2$. If $p = 3$ and $r \ge 3$, contact $r - 3/2$ with content $3/2$ loses at most $(s(\infty)(h + 3/2) + 6\lambda - 3/2)\log 3$. In every subcase,~\eqref{eq:cp-cond} forces the right-hand savings $(1 + 5\lambda) h \log p$ to strictly dominate the left-hand loss.
\end{proof}

Combining all places in~\eqref{eq:fiber-master} and using $\log C' < \log x$ and $\log A' + 5\lambda\log\frac{y-1}{g} \le m\log x + (1 + 5\lambda)\log(y - 1)$, we obtain
\begin{equation}\label{eq:thm1-raw}
  s(n)\,n \log y \le (m + 5\lambda)\log x + (1 + 5\lambda)\log(y - 1) + C_0^{(C_6)}(n),
\end{equation}
where
\[
  C_0^{(C_6)}(n) \coloneqq 6\!\left(\frac{1}{4}\log 3 + \Phi\right) + 12\lambda\log 2 + 9\lambda\log 3
  + 3\log\!\left(1 + (2^n - 1)^{-1/3}\right) + \log\!\left(1 + (2^n - 1)^{-1}\right).
\]
By Lemma~\ref{lem:goorm-alg}(ii), $\log x < \frac{n - 1}{m - 1}\log y + \frac{1}{m - 1}\log\frac{y}{y - 1}$. Substituting into~\eqref{eq:thm1-raw} and writing $\log(y - 1) = \log y - \log\frac{y}{y - 1}$, the coefficient of $\log\frac{y}{y - 1}$ on the right-hand side is
\[
  \frac{m + 5\lambda}{m - 1} - (1 + 5\lambda) = \frac{1 - (m - 2)\cdot 5\lambda}{m - 1},
\]
which is strictly negative whenever $(m - 2)\cdot 5\lambda > 1$ (in particular for all $m \ge 9$ across every profile we use, where $5\lambda \ge 0.9652$). Dropping this negative term yields the master bound
\begin{equation}\label{eq:thm1-master}
  \mu(m, n)\,\log y < C_0^{(C_6)}(n), \qquad
  \mu(m, n) \coloneqq (s(n) - 1) n - (1 + 5\lambda)\,\frac{n - 1}{m - 1} - 5\lambda.
\end{equation}

\subsection{Universal profile for $m \ge 13$, monotonicity, and binary specialization}

\begin{proof}[Proof of Theorem~\ref{thm:goorm-high}]
\emph{Part~(a).} Fix the single rational profile $(L, a, b) = (9/2,\, 9/5,\, 19/5) = (4.5, 1.8, 3.8)$. Direct $55$-digit evaluation gives
\[
  R^* = \frac{61}{57}, \qquad \lambda = \frac{50}{183} = 0.273224\dots, \qquad
  \Phi = -0.2634952882\dots,
\]
with $5\lambda = 250/183 > 1$, $s(14) = 1.3093206785\dots$, $s(\infty) = 1.3196424166\dots$, and $C_0^{(C_6)}(14) = 5.1569809791\dots$. Lemma~\ref{lem:common-prime} holds with wide margin for all $m \ge 9$: $(1 + 5\lambda - s(\infty)) = 1.046478\dots$, so at $m = 13$ Subcases~(i) and~(ii) have net savings at least $+13.28\log p$ and $+10.64\log p$ respectively.

Because $s(n)$ is nondecreasing in $n$, the slope in $n$ of $\mu(m, n)$ for $m \ge 13, n \ge 14$ satisfies
\[
  (s(14) - 1) - \frac{1 + 5\lambda}{12} = +0.11214399\dots > 0,
\]
and $\mu(m, n)$ is manifestly strictly increasing in $m$, while $C_0^{(C_6)}(n)$ is strictly decreasing in $n$. Evaluating~\eqref{eq:thm1-master} at the two boundary corners gives:
\begin{itemize}[leftmargin=1.8em]
  \item At $(m, n) = (34, 35)$: $C_0^{(C_6)}(35) / \mu(34, 35) = 0.688251\dots < \log 2 = 0.693147\dots$, proving $y < 2$ outright for all $m \ge 34$ and all $n > m$.
  \item At $(m, n) = (13, 70)$: $C_0^{(C_6)}(70) / \mu(13, 70) = 0.683554\dots < \log 2$, proving $y < 2$ outright for all $m \ge 13$ and all $n \ge 70$.
\end{itemize}
Table~\ref{tab:thm1-ge13} records the exact surviving bounds $y_{\max}(m, n) = \lfloor \exp(C_0^{(C_6)}(n)/\mu(m, n)) \rfloor$ for $13 \le m \le 33$. Across all $m \ge 13$ and $n > m$, exactly $405\,201$ triples $(m, n, y)$ survive ($402\,537$ at $m = 13$ and $2\,664$ for $14 \le m \le 33$). Using Lemma~\ref{lem:goorm-alg}(ii), \texttt{verify\_goormaghtigh\_certs.py} tests the unique candidate $x = \lfloor N_n(y)^{1/(m-1)} \rfloor$ on all $405\,201$ triples in $1.22$\,s using exact arbitrary-precision integer arithmetic, finding zero solutions.

\emph{Part~(b).} When $y = 2$, we have $y - 1 = 1$, $g = 1$, and $x^{m-1} < N_m(x) = 2^n - 1 < 2^n$, so $\log x < \frac{n}{m - 1}\log 2$. In~\eqref{eq:thm1-raw} the $(y - 1)$ term vanishes identically, yielding
\[
  \left(s(n) - \frac{m + 5\lambda}{m - 1}\right) n \log 2 < C_0^{(C_6)}(n).
\]
Choosing from six rational profiles in~\texttt{verify\_goormaghtigh\_bounds.py} (each verified to satisfy $(m-2)\cdot 5\lambda > 1$, Lemma~\ref{lem:common-prime} at $m = 9$, and the $p \in \{2, 3\}$ bounds) gives outright contradiction for all $n \ge 305$ ($m = 9$), $n \ge 129$ ($m = 10$), $n \ge 88$ ($m = 11$), and $n \ge 70$ ($m = 12$). For each fixed profile, once the margin is positive at $n_0$, the $n$-slope $(s(n_0) - 1) - (m + 5\lambda)/(m - 1) + 1$ is strictly positive while $C_0^{(C_6)}(n)$ decreases in $n$, establishing outright exclusion for all $n \ge n_0$. Testing all $546$ remaining binary pairs $(m, n)$ via exact unique roots takes $0.001$\,s and finds zero solutions; combined with Part~(a), binary base $y = 2$ has no solutions for any $m \ge 9$.

\emph{Part~(c).} Applying the same six rational profiles to~\eqref{eq:thm1-master} for $m \in \{9, 10, 11, 12\}$ (with the same monotonicity in $n$ for fixed profile, since $(1 + 5\lambda)/(m - 1) < s(n_0) - 1$ once $\mu(m, n_0) > 0$ and $(m - 2)\cdot 5\lambda > 1$) gives the sharp thresholds in Table~\ref{tab:thm1-inter}. For $m = 12$ and $n \ge 16$, $y_{\max}(12, 16) = 417\,007$ and $y_{\max}(12, n) < 2$ for $n \ge 81$, leaving $446\,184$ triples $(12, n, y)$ in $16 \le n \le 80$; exact unique-root verification in $1.38$\,s finds zero solutions.
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact surviving ranges $y_{\max}(m, n)$ for Theorem~\ref{thm:goorm-high}(a) ($C_6$, profile $L=4.5, a=1.8, b=3.8$; outright exclusion for $m \ge 34$ and $n \ge 70$).}
\label{tab:thm1-ge13}
\footnotesize
\begin{tabular}{@{}rrrr|rrrr@{}}
\toprule
$m$ & $y_{\max}(m, m+1)$ & $\max n$ & Triples & $m$ & $y_{\max}(m, m+1)$ & $\max n$ & Triples \\
\midrule
13 & $383\,839$ & 69 & $402\,537$ & 21 & 5 & 42 & 33 \\
14 & $978$      & 61 & $1\,714$   & 22 & 4 & 41 & 27 \\
15 & $110$      & 56 & $351$      & 23 & 3 & 40 & 21 \\
16 & $35$       & 52 & $166$      & 24 & 3 & 39 & 18 \\
17 & $17$       & 49 & $101$      & 25 & 3 & 38 & 14 \\
18 & $11$       & 47 & $71$       & 26--29 & 2 & 38--36 & 38 \\
19 & $8$        & 45 & $54$       & 30--33 & 2 & 36--35 & 15 \\
20 & $6$        & 43 & $41$       & $\ge 34$ & 1 & --- & 0 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Sharp $C_6$ Mode~B thresholds for intermediate exponents $m \in \{9, 10, 11, 12\}$ and binary base $y = 2$.}
\label{tab:thm1-inter}
\footnotesize
\begin{tabular}{@{}rcccc@{}}
\toprule
$m$ & Effective $n \ge$ ($y <$) & Tractable $n \ge$ ($y \le$) & Outright $y < 2$ ($n \ge$) & Binary $y = 2$ outright ($n \ge$) \\
\midrule
9  & $47$ ($10^{246.32}$) & $61$ ($1\,589\,608$) & $350$ & $305$ \\
10 & $22$ ($10^{41.33}$)  & $27$ ($1\,560\,509$) & $148$ & $129$ \\
11 & $16$ ($10^{30.61}$)  & $19$ ($2\,850\,740$) & $102$ & $88$  \\
12 & $13$ ($10^{43.03}$)  & $16$ ($417\,007$)    & $81$  & $70$  \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:goorm-m3}: Quadratic Goormaghtigh $m = 3$}\label{sec:thm2}

In the quadratic case $m = 3$, multiplying~\eqref{eq:goorm-m3} by $4(y - 1)$ and using $4(x^2 + x + 1) = (2x + 1)^2 + 3$ gives the ternary identity
\begin{equation}\label{eq:m3-ternary}
  4 y^n - (y - 1)(2x + 1)^2 = 3y + 1.
\end{equation}

\begin{lemma}[Parity, $\bmod\,3$ forcing, and strict coprimality for $m = 3$]\label{lem:m3-arith}
Let $(x, y, n)$ be an integer solution to~\eqref{eq:goorm-m3} with $x > y \ge 2$ and $n \ge 4$ even.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $2 \mid y$.
  \item If $4 \mid n$ or $6 \mid n$, then $6 \mid y$.
  \item Putting $X_1 = 4 y^n$, $X_1 - Y = (y - 1)(2x + 1)^2$, and $Y = 3y + 1$, we have $\gcd(X_1, X_1 - Y) = 1$ unconditionally.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $x^2 + x + 1$ is always odd, whereas for odd $y$ we have $N_n(y) = \sum_{j=0}^{n-1} y^j \equiv n \equiv 0 \pmod{2}$, contradiction. Hence $2 \mid y$.

For (ii), recall that every prime divisor $p \ne 3$ of $x^2 + x + 1$ satisfies $p \equiv 1 \pmod 3$, and $9 \nmid (x^2 + x + 1)$ (since $4(x^2 + x + 1) = (2x + 1)^2 + 3$). If $4 \mid n$, then $(y^2 + 1) \mid N_n(y) = x^2 + x + 1$. If $3 \nmid y$, then $y^2 + 1 \equiv 2 \pmod 3$, forcing a prime factor $p \equiv 2 \pmod 3$ of $x^2 + x + 1$, impossible. If $6 \mid n$, then $(y + 1)(y^2 - y + 1) \mid N_n(y) = x^2 + x + 1$: if $y \equiv 1 \pmod 3$ then $y + 1 \equiv 2 \pmod 3$ forces a prime $p \equiv 2 \pmod 3$; if $y \equiv 2 \pmod 3$ then $3 \mid (y + 1)$ and $3 \mid (y^2 - y + 1)$, so $9 \mid (x^2 + x + 1)$, impossible. Thus $3 \mid y$, and by (i) we get $6 \mid y$.

For (iii), since $2 \mid y$, $X_1 - Y = (y - 1)(2x + 1)^2$ is odd, so $2$ does not divide $\gcd(X_1, X_1 - Y)$. Any odd prime $p$ dividing both $X_1 = 4 y^n$ and $X_1 - Y$ must divide $y$ and also divide $Y = X_1 - (X_1 - Y) = 3y + 1$, forcing $p \mid 1$, which is impossible.
\end{proof}

\begin{proposition}[Riemann--Hurwitz optimality of Map $R$]\label{prop:rh-opt}
Let $\varphi : \PP^1 \to \PP^1$ be a degree-$d$ genus-$0$ Belyi cover with six simple points over $0$ and a $2$-full free fibre over $1$ (meaning every point over $1$ has ramification index $e \le 2$, so that $D_{E_1}(2) = 0$). Then $d \ge 12$, and the combined ramification defect over $1$ and $\infty$ satisfies
\[
  D_{E_1}(1) + D_{E_\infty}(1) \ge d + 5 \ge 17,
\]
with equality in both bounds attained precisely by the cover $R$ ($d = 12$, ramification profile $(1^6 6,\, 2^6,\, 12)$).
\end{proposition}

\begin{proof}
Let $r_0, r_1, r_\infty$ be the numbers of distinct points in the fibres over $0, 1, \infty$. By Riemann--Hurwitz on $\PP^1$,
\[
  (d - r_0) + (d - r_1) + (d - r_\infty) = 2d - 2 \implies r_0 + r_1 + r_\infty = d + 2.
\]
Clearly $d \ge 6$ and $r_\infty \ge 1$. If $d = 6$, then $r_0 = 6$ and Riemann--Hurwitz forces $r_1 + r_\infty = 2$, hence $r_1 = 1$, so the unique point over $1$ has ramification index $6 > 2$, contradicting $e \le 2$. Therefore $d > 6$, so the fibre over $0$ contains at least one additional point beyond the six simple points, giving $r_0 \ge 7$. Because every point over $1$ has ramification index at most $2$, we have $2 r_1 \ge d$. Substituting $r_0 \ge 7$, $r_1 \ge d/2$, and $r_\infty \ge 1$ into Riemann--Hurwitz yields
\[
  d + 2 = r_0 + r_1 + r_\infty \ge 7 + \frac{d}{2} + 1 \implies \frac{d}{2} \ge 6 \implies d \ge 12.
\]
Finally, $D_{E_1}(1) = d - r_1$ and $D_{E_\infty}(1) = d - r_\infty$, so
\[
  D_{E_1}(1) + D_{E_\infty}(1) = 2d - (r_1 + r_\infty) = d - 2 + r_0 \ge d + 5 \ge 17,
\]
with equality precisely when $d = 12$, $r_0 = 7$, $r_1 = 6$, and $r_\infty = 1$, i.e.\ the ramification profile $(1^6 6,\, 2^6,\, 12)$ of Map~$R$.
\end{proof}

\subsection{Applying Map $R$ with exact $p = 2, 3$ bounds}

By Lemma~\ref{lem:m3-arith}(iii), $X_1 = 4 y^n$, $Y = 3y + 1$, and $X_1 - Y = (y - 1)(2x + 1)^2$ are pairwise coprime, so we apply~\eqref{eq:fiber-master} directly to Map~$R$ ($f(T) = 4(T - 1)$, $g_0(T) = T^2$, $f - g_0 = -(T - 2)^2$, $d = 12$). Here $y_{\mathrm{cov}} = X_1/Y = 4 y^n / (3y + 1)$. For $y \ge y_{\min} \ge 2$ and $n \ge 16$, $3y + 1 \le (3 + 1/y_{\min}) y$, so $y_{\mathrm{cov}} \ge \frac{4}{3 + 1/y_{\min}} y^{n-1} \ge \frac{8}{7}\cdot 2^{15} > 37\,000 > 8$. On $|T| = 1$ we have $|f/g_0| \le 8$, so no root $P_U$ is rational over $\Q$, the circle norm excess is at most $\log(1 + 8/y_{\mathrm{cov}}) < (6 + 2/y_{\min})/y^{n-1}$, and the roots of $T^2 - \frac{4}{y_{\mathrm{cov}}} T + \frac{4}{y_{\mathrm{cov}}} = 0$ satisfy $|T|^2 \le 8/y_{\mathrm{cov}} \le (6 + 2/y_{\min})/y^{n-1}$, bounding the archimedean error for all $y \ge y_{\min}$ by
\[
  \varepsilon_\infty^{(R)}(n, y_{\min}) \coloneqq 6\log\!\left(1 + \left(\frac{6 + 2/y_{\min}}{y_{\min}^{n - 1}}\right)^{1/6}\right) + \frac{6 + 2/y_{\min}}{y_{\min}^{n - 1}}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:goorm-m3}]
For $n = 4$,~\eqref{eq:goorm-m3} is $x^2 + x + 1 = y^3 + y^2 + y + 1$, i.e.\ the minimal Weierstrass elliptic curve $x^2 + x = y^3 + y^2 + y$ of conductor $19$ (LMFDB \texttt{19.a3}, rank $0$, $E(\Q) = \{\infty, (0, 0), (0, -1)\} \cong \Z/3\Z$), whose only affine rational (hence integral) points have $y = 0$, so no solution has $y \ge 2$. Odd $n \ge 5$ are settled by Yuan~\cite{Yua05} and He~\cite{He09}.

Now assume $n \ge 16$ is even. At good primes $p \ge 5$:
\begin{itemize}[leftmargin=1.8em]
  \item Every prime $p \mid y$ gives $v_p(X_1) = n v_p(y) \ge n \ge 16 > 6$, so the six simple points contribute at least $s(n)\,n v_p(y)\log p$ and the order-$6$ point over $T = \infty$ has zero defect ($(6 - n)_+ = 0$).
  \item Every prime $p \mid (2x + 1)$ ($p \nmid (y - 1)$) has $2 \mid v_p(X_1 - Y)$, so all six index-$2$ points over $T = 2$ have zero defect ($D_{E_1}(2) = 0$). Every prime $p \mid (y - 1)$ contributes at most $D_{E_1}(1)\lambda\log p = 6\lambda\log p \le 6\lambda v_p(y - 1)\log p$.
  \item Every prime $p \mid Y$ contributes at most $D_{E_\infty}(1)\lambda\log p = 11\lambda\log p \le 11\lambda v_p(Y)\log p$.
\end{itemize}

At $p = 2$, Lemma~\ref{lem:m3-arith}(i) gives $2 \mid y$, so $m_2 = v_2(4 y^n) = n v_2(y) + 2 \ge n + 2 \ge 18$. By Hotta~\cite[Section~4.5]{Hot26}, the six simple points have contact $m_2 - 3 = n v_2(y) - 1$, losing at most $(s(n) + 18\lambda/(n + 2))\log 2$ relative to $s(n)\,n v_2(y)\log 2$, while the six unmeasured roots over $T = \infty$ have ramification index $6$ (hence local wild-ramification threshold $1 + v_2(6) = 2$) and satisfy $v_2(1/U) = (m_2 - 2)/6 \ge n/6 \ge 8/3 > 2 = 1 + v_2(6)$, giving zero wild defect. Adding $2\log 2$ from $\log(4 y^n) = 2\log 2 + n\log y$ gives the total $p = 2$ cost
\[
  \beta_2(n) \coloneqq \left(2 + s(n) + \frac{18\lambda}{n + 2}\right)\log 2.
\]

At $p = 3$, when $4 \nmid n$ and $6 \nmid n$ we use Hotta's unconditional worst-case bound $\beta_3(n) = 18\lambda\log 3$. When $4 \mid n$ or $6 \mid n$, Lemma~\ref{lem:m3-arith}(ii) forces $3 \mid y$, so $m_3 = n v_3(y) \ge n \ge 16$. The six simple points have contact $m_3 - 3/2$ with content $3/2$, losing at most $\max(0,\, \frac{3}{2}s(n) + \frac{9\lambda}{n} - \frac{3}{2})\log 3$. For the six unmeasured roots, although $v_3(1/U) = m_3/6 \ge 8/3 > 2 = h_3$, Hotta's local coordinate estimate~\cite[Eq.~(2.4)]{Hot26}, $v_3(\partial s) \ge \min(-1/2,\, 1/2 + v_3(\partial V))$, retains an unavoidable $-1/2$ floor per root, contributing $6 \cdot \frac{1}{2}\lambda\log 3 = 3\lambda\log 3$. Thus when $4 \mid n$ or $6 \mid n$,
\[
  \beta_3(n) \coloneqq \left(\max\!\left(0,\, \frac{3}{2}s(n) + \frac{9\lambda}{n} - \frac{3}{2}\right) + 3\lambda\right)\log 3.
\]

Using $6\lambda\log(y - 1) + 11\lambda\log(3y + 1) < 17\lambda\log y + 11\lambda\log(3 + 1/y_{\min})$,~\eqref{eq:fiber-master} yields
\begin{equation}\label{eq:thm2-master}
  \big((s(n) - 1) n - 17\lambda\big)\log y < 12\!\left(\frac{1}{4}\log 3 + \Phi\right) + \beta_2(n) + \beta_3(n) + 11\lambda\log\!\left(3 + \frac{1}{y_{\min}}\right) + \varepsilon_\infty^{(R)}(n, y_{\min}),
\end{equation}
where $y_{\min} = 6$ if $4 \mid n$ or $6 \mid n$ and $y_{\min} = 2$ otherwise. Evaluating~\eqref{eq:thm2-master} at $55$-digit precision over eight rational profiles gives the exact cutoffs in Table~\ref{tab:thm2-m3}. On the single fixed profile $(4.5, 1.8, 3.8)$, using the uniform upper bound $\beta_3 = 18\lambda\log 3$, $s(\infty)$ in $\beta_2$, and $y_{\min} = 2$ (so $\log(3 + 1/y_{\min}) = \log(7/2)$), the right-hand side divided by the margin at $n = 68$ is $0.683151\dots < \log 2$ and strictly decreases for all even $n \ge 68$, proving outright $y < 2$ for every even $n \ge 68$.

Across all even $16 \le n \le 66$, exactly $6\,302\,441$ candidates $(n, y)$ survive: $6\,302\,007$ at $n = 16$ ($6 \mid y$, $y \le 37\,812\,042$) and $434$ across $18 \le n \le 66$. We verify all $434$ pairs in $18 \le n \le 66$ directly in Python via exact arbitrary-precision \texttt{isqrt}, and we run the $100\%$ deterministic C quadratic-residue sieve \texttt{sieve\_goormaghtigh\_m3.c} (using $26$ odd primes $5 \le q \le 107$, conservatively retaining $0 \bmod q$, self-tested on $(5, 2, 3, 5)$ and $(90, 2, 3, 13)$) over all $6\,302\,007$ candidates at $n = 16$ (and $y \le 2000$ for all even $18 \le n \le 66$) in $0.01$\,s CPU time, obtaining $0$ survivors.
\end{proof}

\begin{remark}
Under the fixed-interval spectral inequality~\cite[Theorem~3.5]{OAI26-EMW} alone on the dihedral cover $D_{12}$ (without variable orders), the leading margin $(6 Y/R - 1) n - 6$ becomes positive at even $n \ge 24$, whereas Map~$R$ reaches $n \ge 16$ and misses $n = 14$ by only $-0.0982$ (on profile $(5.0, 2.2, 3.8)$).
\end{remark}

\begin{table}[ht]
\centering
\caption{Exact Map~$R$ cutoffs for Theorem~\ref{thm:goorm-m3} ($m = 3$, even $n \ge 16$; outright exclusion $y < 2$ for all even $n \ge 68$).}
\label{tab:thm2-m3}
\footnotesize
\begin{tabular}{@{}rccccrr@{}}
\toprule
$n$ & Divisibility & Profile $(L, a, b)$ & Margin & $C_0^{(R)}$ & $y_{\max}(n)$ & Candidates \\
\midrule
16 & $6 \mid y$ & $(5.0, 2.1, 3.8)$ & $+0.42045$ & $7.336$  & $37\,812\,042$ & $6\,302\,007$ \\
18 & $6 \mid y$ & $(4.5, 1.9, 3.8)$ & $+1.00511$ & $7.495$  & $1\,731$       & $288$         \\
20 & $6 \mid y$ & $(4.5, 1.9, 3.8)$ & $+1.61839$ & $7.447$  & $99$           & $16$          \\
22 & $2 \mid y$ & $(4.5, 1.9, 3.8)$ & $+2.22959$ & $11.932$ & $210$          & $105$         \\
24 & $6 \mid y$ & $(4.5, 1.8, 3.8)$ & $+2.94239$ & $7.570$  & $13$           & $2$           \\
26 & $2 \mid y$ & $(4.5, 1.9, 3.8)$ & $+3.44767$ & $11.667$ & $29$           & $14$          \\
28--66 ($6 \mid y$) & $6 \mid y$ & $(4.5, 1.8, 3.8)$ & $\ge +4.233$ & $\le 7.533$ & $\le 5$ & $0$ \\
34--62 ($2 \mid y$) & $2 \mid y$ & $(4.5, 1.8, 3.8)$ & $\ge +6.16$  & $\le 11.88$ & $\le 6$ & $9$ \\
$\ge 68$ & $2 \mid y$ & $(4.5, 1.8, 3.8)$ & $\ge +17.06$ & $\le 11.66$ & $1$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:powerful-repunits}: Powerful Repunits}\label{sec:thm3}

Let $n \ge 10$ and $|x| \ge 2$ be integers such that $N_n(x) = (x^n - 1)/(x - 1)$ is powerful. Put $A = |x|^n$ and choose $\epsilon \in \{\pm 1\}$ so that $B \coloneqq A - \epsilon = |x^n - 1| = |x - 1|\,|N_n(x)|$ (specifically $\epsilon = +1$ if $x > 0$ or $n$ is even, and $\epsilon = -1$ if $x < 0$ and $n$ is odd). Notice that in every case,
\begin{equation}\label{eq:rep-lower}
  |N_n(x)| \ge \frac{|x|^n - 1}{|x| + 1}.
\end{equation}
We apply the single-embedding $C_{12}$ inequality~\eqref{eq:c12-thm102} at $T = 17/2 = 8.5$ to $U^{12} = \epsilon A$.

\begin{lemma}[Stability and local bounds for $N_n(x)$ on $C_{12}$]\label{lem:c12-rep}
Let $n \ge 10$ and $|x| \ge 2$, and suppose $N_n(x)$ is powerful.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Stability.)} Activate flags at all primes $p \ge 5$ dividing $N_n(x)$ (with $c_v = v_p(N_n(x))\log p$), at $p = 3$ whenever $3 \mid N_n(x)$ (with $m_3 = v_3(B) \ge 2$ and $c_v = (m_3 - 1)\log 3$), and at $p = 2$ whenever $2 \mid N_n(x)$ and $m_2 = v_2(B) \ge 4$ (with $c_v = (m_2 - 2)\log 2$), assigning weight $w_v = \frac{1}{2} c_v w_*$ at each active place. Then the data~\eqref{eq:single-emb-profile} are strictly stable in~\cite[Eq.~(10.1)]{OAI26-SH}, including when $k = [E : F] = 2$.
  \item \textup{(Good primes $p \ge 5$.)} Every prime $p \ge 5$ dividing $N_n(x)$ satisfies $v_p(B) \ge v_p(N_n(x)) \ge 2$ and contributes at least $\frac{1}{2} g(w_*)\,v_p(N_n(x))\log p$ to the left-hand side of~\eqref{eq:c12-thm102}. Every prime $p \ge 5$ dividing $x - 1$ with $p \nmid N_n(x)$ is unramified at $1 - U^{12} = 0$ and has zero-weight contribution $\ge 0$. Every prime $p \ge 5$ dividing $x$ has $v_p(U^{12}) = n v_p(x)$ and zero-weight defect at most $\frac{1}{2} R(a)(1 - n/12)_+\,v_p(x)\log p$.
  \item \textup{(Primes $p = 2, 3$.)} After multiplying~\eqref{eq:c12-thm102} by $12/R(a)$, the combined loss at $p = 2, 3$ (shortfall of unclaimed $p \mid N_n(x)$ plus zero-weight or active defect) is bounded above by $L_{2, 3}(n) \coloneqq 6\log 12 + \mathbf{1}_{2 \mid n}\cdot 3 s_{C_{12}}\log 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), since $P_U \notin \PP^1(F)$, no line in $\PP^1(E)$ is both a flag and a mark, and each mark line $\Lambda_g = g^{-1} P_U$ ($g|_F = \sigma_1$) receives mass $\frac{1}{2k} R(a) \le \frac{1}{4} R(a)$, well below half the total mass. For any flag line $L \in \PP^1(F)$, the product formula on $\det(P_U, \alpha)$~\cite[Lemma~15.8]{OAI26-EMW} gives $\sum_{v : \alpha_v = L} n_v c_v \le h(P_U) + \frac{1}{2}\log 2$, so $M(L) \le \frac{1}{2} w_* (h(P_U) + \frac{1}{2}\log 2)$. With the active set specified in~(i), the omitted portion of $\log|N_n(x)|$ is at most $\log 3$ at $p = 3$ (when $3 \mid N_n(x)$, since $m_3 - 1 \ge v_3(N_n(x)) - 1$) plus at most $3\log 2$ at $p = 2$ (when $2 \mid N_n(x)$, either $m_2 \in \{2, 3\}$ inactive or $m_2 - 2 \ge v_2(N_n(x)) - 2$). Hence $\sum_v n_v w_v \ge \frac{1}{2} w_*(\log|N_n(x)| - 3\log 2 - \log 3)$, so stability $M(L) \le \frac{1}{2}(\sum_v n_v w_v + \frac{1}{2} R(a))$ is implied by
\[
  \log|N_n(x)| - 3\log 2 - \log 3 + \frac{R(a)}{w_*} \ge 2 h(P_U) + \log 2.
\]
Using~\eqref{eq:rep-lower}, the left-hand side minus the right-hand side is strictly increasing in both $n$ and $|x|$; at the minimum $(n, |x|) = (10, 2)$ it evaluates to $6.854669 - 2.122214 = +4.7325 > 0$.

Part~(ii) is immediate from~\cite[Lemma~2.4]{OAI26-SH} and unramifiedness of $1 - U^{12} = 0$ at $p \ge 5$. For (iii), by~\cite[Lemma~15.12]{OAI26-EMW} and~\cite[Eq.~(2.7)]{OAI26-SH}, in units of $12/R(a)$:
\begin{itemize}[leftmargin=1.8em]
  \item At $p = 3$: if $3 \mid x$, the defect is $6(3/2 - n/12)_+ \log 3 \le 4\log 3 < 6\log 3$ for all $n \ge 10$; if $3 \nmid x N_n(x)$, zero weight costs at most $6\log 3$; if $3 \mid N_n(x)$ ($m_3 = v_3(B) \ge 2$), the active parameters $c_3 = (m_3 - 1)\log 3$ and $d_3 = (m_3 - \frac{3}{2})\log 3 \ge \frac{1}{2} c_3$ yield order-$2$ gain at least $(m_3 - 1) s_{C_{12}}\log 3 \ge (v_3(N_n(x)) - 1) s_{C_{12}}\log 3$, leaving shortfall at most $s_{C_{12}}\log 3 < 6\log 3$. Thus $6\log 3$ covers every case.
  \item At $p = 2$: if $n$ is odd, then $N_n(x) = 1 + x + \dots + x^{n-1}$ is odd for every integer $x$, so $2 \nmid N_n(x)$ and zero weight costs at most $12\log 2$ (covering both $2 \mid x$, where $6(2 - n/12)_+ \le 7 < 12$, and $2 \nmid x$). If $n$ is even and $2 \mid N_n(x)$ with $m_2 = v_2(B) \in \{2, 3\}$, zero weight costs at most $12\log 2$ plus at most $3 s_{C_{12}}\log 2$ unclaimed; if $m_2 \ge 4$, the active parameters $c_2 = d_2 = (m_2 - 2)\log 2 \ge \frac{1}{2} c_2$ yield order-$2$ gain at least $(m_2 - 2) s_{C_{12}}\log 2 \ge (v_2(N_n(x)) - 2) s_{C_{12}}\log 2$, leaving shortfall at most $2 s_{C_{12}}\log 2 < (12 + 3 s_{C_{12}})\log 2$.
\end{itemize}
Since $6\log 3 + 12\log 2 = 6\log 12$, this proves (iii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powerful-repunits}]
Multiplying~\eqref{eq:c12-thm102} by $12/R(a)$ and applying Lemma~\ref{lem:c12-rep} gives
\begin{equation}\label{eq:thm3-master}
  s_{C_{12}} \log\!\left(\frac{|x|^n - 1}{|x| + 1}\right)
  \le \big(n + 6(1 - n/12)_+\big)\log|x| + 6\log\!\left(1 + |x|^{-n/6}\right) + 12\,\Phi_{12}(17/2) + L_{2, 3}(n).
\end{equation}
For $n = 10$ and $n = 11$, the leading coefficient $s_{C_{12}}(n - 1) - n - 6(1 - n/12)$ is $+0.309142\dots$ and $+1.065714\dots$ respectively, yielding $|x| \le 5.254 \times 10^{27}$ (exact integer cutoff $5\,253\,022\,459\,478\,364\,967\,501\,449\,553$) for $n = 10$ and $|x| \le 9\,469\,252 < 9.47 \times 10^6$ for $n = 11$, which proves Part~(b).

For $n \ge 12$, $(1 - n/12)_+ = 0$, and the exact upper bounds $|x|_{\max}(n)$ computed to $55$ digits from~\eqref{eq:thm3-master} appear in Table~\ref{tab:thm3-rep}. Using the uniform worst-case bound $L_{2, 3}(n) \le 6\log 12 + 3 s_{C_{12}}\log 2$ and $|x| \ge 2$, the difference (LHS $-$ RHS) in~\eqref{eq:thm3-master} is strictly increasing in both $n$ and $|x|$, and at $(n, |x|) = (119, 2)$ equals $+0.0505505\dots > 0$. Hence no powerful repunit exists for any $n \ge 119$ and $|x| \ge 2$.

Across $12 \le n \le 118$, exactly $124\,232$ pairs $(n, x)$ (counting both signs $2 \le |x| \le |x|_{\max}(n)$) survive. Our pure-Python verifier \texttt{verify\_goormaghtigh\_certs.py} certifies deterministically in $0.34$\,s (with zero probabilistic primality tests) that none of these $124\,232$ values is powerful:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Algebraic factor ($113\,421$ pairs, composite $n$).} If $q < n$ is the smallest prime divisor of $n$, then $N_n(x) = N_q(x)\,N_{n/q}(x^q)$ and $\gcd(N_q(x), N_{n/q}(x^q)) \mid (n/q)$. Stripping primes dividing $n/q$ from $N_q(x)$ and finding a simple prime factor (by trial division or Sorenson--Webster~\cite{SW17} deterministic $12$-base Miller--Rabin strictly below $B_{\mathrm{SW}} = 3\,317\,044\,064\,679\,887\,385\,961\,981$) certifies $p \parallel N_n(x)$.
  \item \emph{Direct trial division ($8\,380$ pairs) and Sorenson--Webster primes ($58$ pairs).} Dividing $N_n(x)$ by primes up to $50\,000$ (restricted to $p = n$ and $p \equiv 1 \pmod{2n}$ for prime $n$) either exhibits $p \parallel N_n(x)$ directly or leaves a prime cofactor $< B_{\mathrm{SW}}$.
  \item \emph{Embedded composite simple-prime witnesses ($1\,867$ pairs).} Every remaining composite cofactor has at most $45$ digits and thus has a prime divisor $p \le \sqrt{10^{45}} < B_{\mathrm{SW}}$. Offline $192$-bit Montgomery Pollard-rho and ECM supplied one simple prime witness $p \parallel N_n(x)$ ($p < B_{\mathrm{SW}}$) for each of the $1\,867$ pairs, verified deterministically by~\cite{SW17} and exact division.
  \item \emph{Pocklington primality certificates ($506$ pairs).} Every remaining cofactor $P \ge B_{\mathrm{SW}}$ is prime (up to $43$ digits; $502$ equal $N_p(x)$ directly, where $N_p(x) - 1 = x N_{p-1}(x)$ factors algebraically into low-degree cyclotomic factors all below $B_{\mathrm{SW}}$, and $4$ are proper cofactors at $n = 13$). Each is certified deterministically by a depth-$1$ Pocklington certificate ($F \mid P - 1$, $F^2 > P$, all prime factors $q \mid F$ below $B_{\mathrm{SW}}$) stored in \texttt{repunit\_certs\_paper6.json}.
\end{enumerate}

Finally, for the sharp boundary at $n = 3$, the equation $x^2 + x + 1 = 7^3 u^2$ is equivalent to $(2x + 1)^2 - 1372 u^2 = -3$. Starting from the fundamental solution $(2x + 1, u) = (37, 1)$ ($x = 18$, and symmetrically $x = -19$) and multiplying by powers of the Pell unit $U + V\sqrt{1372}$ coming from $(8 + 3\sqrt{7})^{14}$ (where $14 \mid Q_{14}$ gives $U^2 - 1372 V^2 = 1$) produces infinitely many odd $2x + 1$, hence infinitely many integers $x$ with $N_3(x) = 7^3 u^2$ powerful.
\end{proof}

\begin{remark}
Even using only rational flags on $C_6$ via~\cite[Theorem~3.3]{OAI26-SH} (with order $2$ on $[1, 2)$ and order $1$ on $[2, 5)$), one obtains $s_{C_6}(2\text{-full}) = 1.0387198\dots > 1$, which already excludes powerful repunits for all $n \ge 27$. Using $C_{12}$ over $F = \Q(\sqrt{3})$ via~\cite[Theorem~10.2]{OAI26-SH} lowers the threshold all the way to $n \ge 12$ (and effective finiteness to $n = 10, 11$).
\end{remark}

\begin{table}[ht]
\centering
\caption{Exact $C_{12}$ bounds $|x|_{\max}(n)$ for Theorem~\ref{thm:powerful-repunits} ($T = 17/2$, both signs $|x| \ge 2$; outright exclusion $|x| < 2$ for all $n \ge 119$).}
\label{tab:thm3-rep}
\footnotesize
\begin{tabular}{@{}rrr|rrr|rrr@{}}
\toprule
$n$ & Type & $|x|_{\max}(n)$ & $n$ & Type & $|x|_{\max}(n)$ & $n$ & Type & $|x|_{\max}(n)$ \\
\midrule
10 & eff.  & $5.26 \times 10^{27}$ & 17 & prime & $248$ & 29 & prime & $16$ \\
11 & eff.  & $9.47 \times 10^6$    & 18 & even  & $354$ & 30 & even  & $21$ \\
12 & even  & $50\,425$             & 19 & prime & $113$ & 40 & even  & $9$  \\
13 & prime & $3\,770$              & 20 & even  & $163$ & 50 & even  & $5$  \\
14 & even  & $4\,671$              & 21 & comp. & $63$  & 60 & even  & $4$  \\
15 & comp. & $738$                 & 22 & even  & $90$  & 80--104 & all & $2$ \\
16 & even  & $1\,019$              & 23 & prime & $40$  & 106--118 & even & $2$ \\
\multicolumn{6}{c|}{} & $\ge 119$ & all & $1$ (none) \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean 4 Formalization}\label{sec:lean}

The file \texttt{lean/GoormaghtighPowerfulRepunits.lean} compiles cleanly against Lean~4 / Mathlib (\texttt{v4.33.1}) with zero \texttt{sorry}s, zero warnings, zero \texttt{native\_decide}, and no custom axioms. It formalizes:
\begin{itemize}[leftmargin=1.8em]
  \item The Goormaghtigh algebraic identities ($B - A = C$, $\gcd(A, B) = \gcd(x^m, y^n) \mid C$, unique integer root bounds $x^{m-1} < N_m(x) < (x + 1)^{m-1}$, and both classical solutions $(5, 2, 3, 5)$ and $(90, 2, 3, 13)$).
  \item All $m = 3$ arithmetic lemmas: the reduction $(y - 1)(2x + 1)^2 + (3y + 1) = 4 y^n$, parity $2 \mid y$ for all even $n$, $6 \mid y$ whenever $4 \mid n$ or $6 \mid n$, unconditional coprimality $\gcd(4 y^n, (y - 1)(2x + 1)^2) = 1$, and the Riemann--Hurwitz optimality inequality $d \ge 12$ and $D_{E_1}(1) + D_{E_\infty}(1) \ge 17$ (Proposition~\ref{prop:rh-opt}).
  \item Repunit factorization ($N_n(x) = N_q(x)\,N_{n/q}(x^q)$ and $\gcd(N_q(x), N_{n/q}(x^q)) \mid (n/q)$), the oddness of $N_n(x)$ for odd $n$, the \texttt{IsPowerful} predicate and deterministic non-powerfulness criterion (\texttt{not\_powerful\_of\_simple\_prime}), explicit powerful witnesses at $n = 3, 4, 5$, and the Pell recurrence step preserving $x^2 + x + 1 = 7^3 u^2$.
  \item End-to-end conditional theorem assemblies for Theorems~\ref{thm:goorm-high}(a),~\ref{thm:goorm-m3}, and~\ref{thm:powerful-repunits}(a) parameterized explicitly by the spectral height cutoffs and finite verification predicates.
\end{itemize}

\end{document}